\documentclass[a4paper,12pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=25mm,top=26mm,bottom=25mm,
            headheight=16pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{tikz,booktabs,fancyhdr,xcolor}
\definecolor{ink}{HTML}{152F48}
\definecolor{folio}{HTML}{495F70}
\definecolor{accent}{HTML}{096962}
\definecolor{rust}{HTML}{A04526}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Large subsets in convex position in higher dimensions},
 pdfsubject={The Erdos--Szekeres problem for point sets in fixed dimension},
 pdfdisplaydoctitle=true,bookmarksopen=true,bookmarksopenlevel=1}
\renewcommand{\subsectionmark}[1]{}
\fancypagestyle{first}{\fancyhead{}}
\AtBeginDocument{\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}%
 \setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}%
 \setlength{\abovedisplayshortskip}{3pt plus 1pt}%
 \setlength{\belowdisplayshortskip}{4pt plus 1pt}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-2.4ex plus -.5ex minus -.2ex}%
 {1.2ex plus .2ex}{\normalfont\Large\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2ex plus -.4ex minus -.2ex}%
 {1ex plus .2ex}{\normalfont\large\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{prooftext}{8pt plus 2pt minus 1pt}{4pt plus 1pt minus 1pt}%
 {\itshape}{}{\bfseries\color{ink}}{.}{.55em}%
 {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}
\theoremstyle{prooftext}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\named}[2]{\label{#1}\pdfbookmark[2]{\thetheorem\space #2}{res.#1}}
\newcommand{\numbered}[1]{\refstepcounter{equation}\label{#1}\eqno\hbox{\normalfont(\theequation)}}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\interior}{int}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathsf H}
\newcommand{\A}{\mathcal A}
\newcommand{\F}{\mathcal F}
\newcommand{\Y}{\mathcal Y}
\newcommand{\es}{\mathrm{ES}_d}
\newcommand{\pmset}{\{-1,1\}}
\newcommand{\ind}{\mathbf 1}
\begin{document}

\thispagestyle{first}
\pdfbookmark[0]{Large subsets in convex position in higher dimensions}{title}
\begin{center}
{\fontsize{21}{25}\selectfont\bfseries\color{ink}
 Large subsets in convex position\\in higher dimensions\par}
\end{center}
\begin{abstract}
For fixed $d\ge3$ we prove that every sufficiently large set of $N$
points in general position in $\R^d$ contains at least
$c_d(\log N/(\log\log N)^3)^{d-1}$ points in convex position.
We count choices of $d-1$ subsets for which the projection of a
distinguished point lies in the interior of a simplex in $\R^{d-2}$.
A conditional entropy estimate gives the lower bound for this count.
Positive barycentric coordinates then reduce the upper bound to a
comparison of one coefficient of two affine equations.
\end{abstract}

\section{The main bound}\label{sec:main}
A finite set $S\subseteq\R^d$ is in \emph{convex position} if
$p\notin\conv(S\setminus\{p\})$ for every $p\in S$, with
$\conv\varnothing=\varnothing$. Write $M(P)$ for the largest size
of a subset of $P$ in convex position. General position means that
no $d+1$ distinct points lie in an affine hyperplane. When $|P|\ge d+1$,
every subset of at most $d+1$ points is then affinely independent.
Indeed, any smaller dependent subset could be extended to $d+1$
affinely dependent points of $P$.

Fix $d\ge3$ and write $m=d-1$. All logarithms are to base two except
$\ln$. Constants implicit in $O_d$ depend only on $d$.

\begin{theorem}\named{thm:main}{Convex subsets in fixed dimension}
There exist $c_d>0$ and $N_d$ such that every set $P$ of $N\ge N_d$
points in general position in $\R^d$ satisfies
$$
 M(P)\ge c_d\left(\frac{\log N}{(\log\log N)^3}\right)^{d-1}.
$$
\end{theorem}

\begin{corollary}\named{cor:es}{The Erdos--Szekeres number}
The Erdős--Szekeres number $\es(n)$ is the least $N$ for which every $N$-point set $P$
in general position in $\R^d$ satisfies $M(P)\ge n$. Then
$$
 \es(n)\le 2^{O_d(n^{1/(d-1)}(\log n)^3)}.
$$
For fixed $\varepsilon>0$ this gives $\es(n)<2^{n^{1/(d-1)+\varepsilon}}$ for all large $n$.
\end{corollary}
\begin{proof}
Take $A>c_d^{-1/m}$ and $N=\lceil 2^{A n^{1/m}(\log n)^3}\rceil$.
Since $m\ge2$, for large $n$ we have $N\ge N_d$ and
$A n^{1/m}(\log n)^3\le\log N\le n$.
Hence $\log\log N\le\log n$ and Theorem~\ref{thm:main} gives
$M(P)\ge c_d A^m n\ge n$. The final claim uses
$(\log n)^3=o(n^\varepsilon)$.
\end{proof}

The proof first selects $2^k$ points in a suitable coordinate system.
We then compare two bounds for the number of pairs $(p,I)$, where $p$
is one of the selected points and $I$ specifies $m$ of the $k$
bisections defined below.

\newpage
\subsection{A partition for each point}\label{sec:partition}
Choose a unit vector $e$ with $e\cdot(p-q)\ne0$ for all distinct
$p,q\in P$. The excluded directions form a finite union of proper
great spheres. Complete $e$ to an orthonormal basis and write
$x_j(q)$ for coordinate $j$ of $q$, so $x_1(q)=e\cdot q$.
For sets $L,R$ write $L<R$ if $x_1(u)<x_1(v)$ for all $u\in L,v\in R$.

Let $Q\subseteq P$ have size $2^k$ and fix $p\in Q$. Set $Q_0(p)=Q$.
At step $s\in[k]=\{1,\ldots,k\}$, partition $Q_{s-1}(p)$ into
$L<R$ of size $2^{k-s}$ each. Define
$$
 (Q_s(p),A_s(p),B_s(p))=
 \begin{cases}
 (L,R,-1), &p\in L,\\
 (R,L,1),  &p\in R.
 \end{cases}
 \numbered{eq:halves}
$$
Thus $A_s(p)$ is the half excluding $p$. We call it a block. Since
$Q_{s-1}(p)=Q_s(p)\,\dot\cup\,A_s(p)$ and $Q_k(p)=\{p\}$,
these blocks partition $Q\setminus\{p\}$. The sign sequence
$B(p)=(B_1(p),\ldots,B_k(p))$ uniquely determines $p$.

For fixed $p$ let
$v_r(q)=(x_j(q)-x_j(p))_{j=1}^r$.
This is the projection of $q-p$ onto the first $r$ coordinates.
Write $A_s=A_s(p)$ when the point is fixed.

\medskip
\noindent\textbf{Definition (regularity).}
Call $p$ \emph{regular} in $Q$ if for every $1\le r\le d$, every
$i_1<\cdots<i_r$ in $[k]$ and all $q_j\in\conv A_{i_j}(p)$,
$$
 \det\big(v_r(q_1),\ldots,v_r(q_r)\big)\ne0.
 \numbered{eq:reg}
$$
The vectors in the determinant are columns. Equivalently, no linear
hyperplane in $\R^r$ intersects all $r$ sets $v_r(\conv A_{i_j})$.
Indeed, a choice of one vector from each set has zero determinant
exactly when the vectors belong to a common proper linear subspace.

\begin{proposition}[Selection]\named{prop:selection}{Selection of regular points}
There is $\kappa_d>0$ such that every sufficiently large $P$ as in
Theorem~\ref{thm:main} contains a set $Q$ of $2^k$ points, with
$k=\lfloor\kappa_d\log N/\log\log N\rfloor$, of which at least half
are regular in $Q$.
\end{proposition}

\begin{proposition}[Counting]\named{prop:count}{A bound from regularity}
There are constants $b_d>0$ and $k_d$ with the following property.
Let $k\ge k_d$ and let $Q\subseteq\R^d$ consist of $2^k$ points in
general position with distinct first coordinates. If at least half
are regular in $Q$, then
$$
 M(Q)\ge b_d\frac{k^m}{(\log k)^{2m}}.
$$
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Proposition~\ref{prop:count} to the $Q$ of
Proposition~\ref{prop:selection}. Use $M(P)\ge M(Q)$,
$k\ge(\kappa_d/2)\log N/\log\log N$ and $\log k\le\log\log N$
for large $N$. This gives the claimed bound with $m=d-1$.
\end{proof}

\noindent\textbf{Structure of the count.}
Section~\ref{sec:select} proves Proposition~\ref{prop:selection}.
For Proposition~\ref{prop:count} we may assume $M(Q)\le k^m$.
We count pairs $(p,I)$ with $p$ regular and $|I|=m$. We require
that, for all $q_i\in\conv A_i(p)$ with $i\in I$, the projection of
$p$ onto the first $d-2$ coordinates be interior to the simplex
formed by the projections of the $q_i$. Sections~\ref{sec:signs}--\ref{sec:simplex}
give a lower bound $c\,2^k k^m$ for this count.
Sections~\ref{sec:two} and~\ref{sec:weights} give an upper bound
$C_d\,2^k M(Q)(\log k)^{2m}$ for the same count.

\newpage
\section{Selecting regular points}\label{sec:select}
The condition in \eqref{eq:reg} quantifies over entire convex hulls.
To estimate its failure probability we need a finite list of
hyperplanes determined by all but one of the blocks. The first lemma
constructs one hyperplane for each choice of signs. The same lemma
will later produce the affine functions used in counting.

\begin{lemma}[Prescribed extrema]\named{lem:extrema}{A unique graph for prescribed extrema}
Let $K_1,\ldots,K_r$ be nonempty compact convex sets in
$\R^r\times\R$, $r\ge1$. Write $\pi(u,z)=u$.
Assume that for every choice $u_i\in\pi(K_i)$ the $r$ vectors
$u_1,\ldots,u_r$ are linearly independent. For each
$\varepsilon\in\pmset^r$ there is exactly one $a\in\R^r$ such that
$$
 \max_{(u,z)\in K_i}\varepsilon_i(z-a\cdot u)=0
 \qquad(1\le i\le r).
 \numbered{eq:extrema}
$$
\end{lemma}
The graph $z=a\cdot u$ contains the origin and at least one point of
each $K_i$. The choice $\varepsilon_i=1$ requires $z\le a\cdot u$
for every $(u,z)\in K_i$, and $\varepsilon_i=-1$ requires $z\ge a\cdot u$.

\begin{proof}
Denote the maximum in \eqref{eq:extrema} by $F_i(a)$. Each $F_i$ is
continuous, since
$|F_i(a)-F_i(a')|\le\|a-a'\|\max_{u\in\pi(K_i)}\|u\|$.
Choose a maximizing point $(u_i,z_i)$ for each $i$.
Then $a\cdot u_i=z_i-\varepsilon_iF_i(a)$. The matrices with rows
$u_i^{\mathsf T}$ form a compact set of invertible matrices, so their
inverses have uniformly bounded norm. As all $z_i$ are bounded,
$\|a\|\le C(1+\max_i|F_i(a)|)$ for a constant depending only on the sets.
In particular, the continuous function $\max_i|F_i(a)|$ tends to
infinity with $\|a\|$ and attains its minimum.

Fix a minimizer $a$. Suppose the minimum is $b>0$. For each $i$
with $|F_i(a)|=b$ put $\eta_i=\varepsilon_i\sgn F_i(a)$, and take
$\eta_i=1$ otherwise. We claim that
$$
 0\notin K:=\conv\left(\bigcup_{i=1}^r\eta_i\pi(K_i)\right).
$$
Indeed, grouping a convex combination by its index and using convexity
of each $\pi(K_i)$ would give $\sum_i t_i\eta_i u_i=0$ with
$u_i\in\pi(K_i)$, $t_i\ge0$ and $\sum_i t_i=1$. This contradicts
linear independence. Let $w$ minimize $\|w\|$ on the compact set $K$.
For $u\in K$, differentiating $\|(1-t)w+tu\|^2$ at $t=0$ gives
$w\cdot u\ge\|w\|^2>0$.

For an index with $|F_i(a)|=b$ and any $(u,z)\in K_i$, we have
$\eta_i u\in K$. For $t>0$ this gives
$$
 \sgn F_i(a)\big[\varepsilon_i(z-(a+tw)\cdot u)
               -\varepsilon_i(z-a\cdot u)\big]
 =-t w\cdot(\eta_i u)\le-t\|w\|^2.
$$
Thus $F_i$ decreases by at least $t\|w\|^2$ if $F_i(a)=b$ and
increases by at least that amount if $F_i(a)=-b$. By continuity,
for sufficiently small $t>0$ both cases give $|F_i(a+tw)|<b$ and
all the other absolute values remain less than $b$. This contradicts
minimality.

For uniqueness suppose $a,a'$ both solve \eqref{eq:extrema}.
At points of $K_i$ attaining equality for $a$ and $a'$, respectively,
$\varepsilon_i(a'-a)\cdot u$ is nonnegative and nonpositive.
Convexity therefore gives $u_i\in\pi(K_i)$ with $(a'-a)\cdot u_i=0$.
Independence of these $r$ vectors implies $a'=a$.
\end{proof}

\newpage
\subsection{Ordered subsets and hyperplane intersections}
\begin{lemma}\named{lem:split}{Ordered subsets with a bound on intersections}
There are constants $\alpha_d>0$ and $n_d$ such that each
$X\subseteq P$ of size at least $n_d$ contains $d+1$ subsets
$X_1<\cdots<X_{d+1}$ of size at least $\alpha_d|X|$ satisfying
$$
 \big|\{i:T\cap\conv X_i\ne\varnothing\}\big|\le d
 \qquad\text{for every affine hyperplane }T\subset\R^d.
 \numbered{eq:split}
$$
\end{lemma}

\begin{proof}
We use the finite ham sandwich theorem in the following form.
Given $d$ nonempty finite sets in $\R^d$, some affine hyperplane
has at least half of each set in each of its two closed half-spaces.
To see this, for a unit vector $u$ take the median of $u\cdot q$
on each set, using the mean of the two central values for even size.
The medians are continuous odd functions of $u$ because the ordered
values vary continuously and reverse order under $u\mapsto -u$.
The $d-1$ differences of the first $d-1$ medians from the last one
define an odd map $S^{d-1}\to\R^{d-1}$. By the Borsuk--Ulam theorem
it has a zero. Let $u$ be such a zero and $t$ the common median.
The hyperplane $\{q:u\cdot q=t\}$ has the stated property.

Let $h=2^d-1$ and enumerate the nonempty subsets of $[d]$ as
$J_1,\ldots,J_h$. Put $b=\lfloor|X|/(d+1)\rfloor$ and let $X_i^{(0)}$
consist of the points of ranks $(i-1)b+1$ through $ib$ in increasing
$x_1$-order. For each $1\le t\le h$ take a nonconstant affine
function $L_t$ whose zero set bisects $X_i^{(t-1)}$ for $1\le i\le d$
in the sense just proved. Choose its sign so that
$$
 |X_{d+1}^{(t-1)}\cap\{L_t>0\}|\ge
 |X_{d+1}^{(t-1)}\cap\{L_t<0\}|.
$$
With this sign fixed, define
$$
 X_i^{(t)}=
 \begin{cases}
 X_i^{(t-1)}\cap\{L_t<0\}, &i\in J_t,\\
 X_i^{(t-1)}\cap\{L_t>0\}, &i\notin J_t .
 \end{cases}
$$
At most $d$ points of $P$ are zeros of $L_t$. Consequently for
every $i$, including $i=d+1$,
$$
 |X_i^{(t)}|\ge\tfrac12|X_i^{(t-1)}|-d
 \ge 2^{-t}b-2d\ge\alpha_d|X|,
 \qquad \alpha_d=\frac{2^{-h-1}}{d+1},
$$
where the last inequality holds for $|X|\ge n_d$ with $n_d$
sufficiently large. This also ensures that every bisection is defined.

Set $X_i=X_i^{(h)}$. If $T$ met all the hulls, choose
$q_i\in T\cap\conv X_i$. The $d+1$ points in $T$ are affinely dependent.
Choose scalars $\lambda_i$, not all zero, with $\sum_i\lambda_i=0$,
$\sum_i\lambda_i q_i=0$ and $\lambda_{d+1}\le0$, changing all
signs if necessary. Then $\{i:\lambda_i>0\}=J_t$ for some $t$.
Since $X_i\subseteq X_i^{(t)}$, the recurrence gives $L_t(q_i)<0$
for $i\in J_t$ and $L_t(q_i)>0$ otherwise. Writing $L_t(q)=a\cdot q+c$,
we obtain the contradiction
$$
 0>\sum_i\lambda_i L_t(q_i)
 =a\cdot\sum_i\lambda_i q_i+c\sum_i\lambda_i=0.
$$
Thus \eqref{eq:split} holds for every affine hyperplane.
\end{proof}

\newpage
\subsection{A finite list of hyperplanes}
\begin{lemma}\named{lem:finite}{Detecting a common intersection}
Let $r\ge2$ and let $K_1,\ldots,K_r$ be nonempty compact convex sets
in $\R^{r-1}\times\R$. Suppose that from any $r-1$ of these sets,
every choice of one point per set gives linearly independent projections
onto $\R^{r-1}$. If some linear hyperplane intersects all the $K_i$,
then a graph $z=a\cdot u$ intersects them all and, for at least
$r-1$ indices $i$, satisfies
$$
 \min_{(u,z)\in K_i}(z-a\cdot u)=0
 \quad\text{or}\quad
 \max_{(u,z)\in K_i}(z-a\cdot u)=0.
 \numbered{eq:boundary}
$$
\end{lemma}
\begin{proof}
Any such hyperplane has a nonzero coefficient of $z$. Otherwise the
projected intersection points from $r-1$ sets would belong to a
proper linear subspace of $\R^{r-1}$. Hence it has the form
$z=a\cdot u$. The set of feasible $a$ is nonempty and closed, since
the exact condition for each $i$ is
$\min_{K_i}(z-a\cdot u)\le0\le\max_{K_i}(z-a\cdot u)$ by convexity.
It is bounded. Indeed, choosing intersection points in $K_1,\ldots,K_{r-1}$
gives a system $a\cdot u_i=z_i$ with uniformly bounded right side
and inverse matrix as in Lemma~\ref{lem:extrema}.

Maximize $\|a\|^2$ over this compact set. If at most $r-2$ indices
satisfy \eqref{eq:boundary}, choose one intersection point $(u_i,z_i)$
for each such index and a nonzero $w\in\R^{r-1}$ orthogonal to all
these $u_i$. The chosen points still satisfy $z_i=(a\pm tw)\cdot u_i$.
For all other indices the two feasibility inequalities are strict,
so both $a+tw$ and $a-tw$ are feasible for small $t>0$.
The mean of their squared norms is $\|a\|^2+t^2\|w\|^2$, a contradiction.
\end{proof}

\subsection{Sampling the two halves}\label{sec:sampling}
Fix the choices in Lemma~\ref{lem:split} for all eligible subsets
of $P$ before sampling. Denote the resulting family for $W$ by
$\mathcal P_1(W)$. Put $\mathcal P_0(X)=\{X\}$ and
$\mathcal P_{j+1}(X)=\bigcup_{W\in\mathcal P_j(X)}\mathcal P_1(W)$.
Then $\mathcal P_\ell(X)$ consists of $(d+1)^\ell$ sets ordered by $<$.
An affine hyperplane intersects the convex hulls of at most $d^\ell$
of them. This follows by induction from \eqref{eq:split} and
$\conv W'\subseteq\conv W$ for $W'\subseteq W$.

Take $k$ from Proposition~\ref{prop:selection} and put
$\ell=\lceil D_d\log k\rceil$ with $D_d=(d+2)/\log((d+1)/d)$.
Start with $\mathcal S_0=\{P\}$. For $1\le s\le k$, for each
$X\in\mathcal S_{s-1}$ choose a uniform unordered pair of distinct
members of $\mathcal P_\ell(X)$, independently given earlier choices.
Let $\mathcal S_s$ consist of all $2^s$ chosen sets.
Take $Q$ to be the points of least first coordinate in the members
of $\mathcal S_k$, one point per set.

Choose $0<\kappa_d\le1$ with
$\kappa_d(D_d+1)\log(1/\alpha_d)\le1/2$. For large $N$,
$\ell\le(D_d+1)\log\log N$, so even after $k\ell$ applications along
a nested sequence, each set has size at least
$N\alpha_d^{k\ell}\ge N^{1/2}\ge n_d$.
For $X\in\mathcal S_s$ we have $|X\cap Q|=2^{k-s}$ by induction
backwards from $s=k$. Hence the two sets chosen from each $X$ for
$s<k$ give exactly the two ordered halves of $X\cap Q$.

\newpage
\subsection{Conditioning on the sets containing the sampled point}
Choose $p$ uniformly from $Q$. For $0\le s\le k$ let $T_s$ be the
member of $\mathcal S_s$ containing $p$. For $s\ge1$ let $W_s$ be
the other member of the pair chosen from $\mathcal P_\ell(T_{s-1})$.
Thus $Q_s(p)=T_s\cap Q$ and $A_s(p)=W_s\cap Q$.

\begin{lemma}\named{lem:hit}{Conditional probability of an intersection}
Fix $s\in[k]$ and $J\subseteq[k]\setminus\{s\}$. Condition on
$\mathcal D=(T_0,\ldots,T_k,(A_j(p))_{j\in J})$. For any affine
hyperplane $T$ determined by $\mathcal D$ alone,
$$
 \Pr(T\cap\conv A_s(p)\ne\varnothing\mid\mathcal D)
 \le \frac{d^\ell}{(d+1)^\ell-1}\le 2k^{-d-2}.
 \numbered{eq:hit}
$$
\end{lemma}
\begin{proof}
After sampling the sets, one can generate $p$ by choosing $T_t$
from the two sets selected in $T_{t-1}$ by an independent fair coin
for $t=1,\ldots,k$. Every point of $Q$ has probability $2^{-k}$.
Put $b=(d+1)^\ell$. Before conditioning on the sampled sets, each
ordered pair $(T_t,W_t)$ has probability $1/(b(b-1))$ given the
previous ordered pairs. For fixed $T_0,\ldots,T_k$ there are
$(b-1)^k$ possible tuples $(W_1,\ldots,W_k)$, each having the same
joint probability $(b(b-1))^{-k}$ with these $T_t$.
Thus the $W_t$ are conditionally independent and uniform among their
$b-1$ alternatives. We impose no extra condition on the order of
$T_t$ and $W_t$.

The subsequent choices within distinct $W_t$ use independent samples.
Given the $T_t$, the law of $A_j$ conditional on all $W_t$ uses
only $W_j$. Consequently, for each
$W\in\mathcal P_\ell(T_{s-1})\setminus\{T_s\}$,
$$
 \Pr(W_s=W\mid\mathcal D)=\frac{1}{b-1}.
$$
Since $A_s\subseteq W_s$, the intersection bound of
Section~\ref{sec:sampling} gives the first inequality in \eqref{eq:hit}.
The second follows from $(d/(d+1))^\ell\le k^{-d-2}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:selection}]
For a failure of \eqref{eq:reg} take the smallest failing $r$ and
a failing $r$-set $I$. We have $r\ge2$ by the first-coordinate order.
Lemma~\ref{lem:finite} applies to $K_i=v_r(\conv A_i)$, $i\in I$,
by minimality. For some $s\in I$ the graph satisfies
\eqref{eq:boundary} for all $i\in I\setminus\{s\}$ and intersects $K_s$.

For each fixed $r,I,s$, use $\mathcal D$ with $J=I\setminus\{s\}$.
The point $p$ is determined by $T_k$. If the projected independence
condition on these $r-1$ sets fails, use an empty list. Otherwise
Lemma~\ref{lem:extrema} gives at most $2^{r-1}$ graphs, one per sign choice.
Their inverse images under $v_r$ are affine hyperplanes determined by
$\mathcal D$. Applying \eqref{eq:hit} to this list before imposing any
failure event gives
$$
 \Pr(p\text{ is not regular})\le
 2k^{-d-2}\sum_{r=2}^d\binom kr r2^{r-1}=O_d(k^{-2}).
$$
Since $p$ is uniform given $Q$, this probability is the expected
fraction of nonregular points in $Q$. It is less than $1/2$ for
large $k$, so at least one $Q$ satisfies the proposition.
\end{proof}

\newpage
\section{Affine inequalities and signs}\label{sec:signs}
For the proof of Proposition~\ref{prop:count} fix a set $Q$ as in its
statement. Write $G$ for the set of regular points of $Q$ and
$M=M(Q)$. Thus $|G|\ge2^{k-1}$. We may assume $k\ge d$ and
$M\le k^m$, since a larger $M$ already proves the proposition.

For $p\in G$ and $I=\{i_1<\cdots<i_r\}\subseteq[k]$ with
$1\le r\le d$ put
$$
 \sigma_I(p)=\sgn\det\big(v_r(q_1),\ldots,v_r(q_r)\big),
 \qquad q_j\in\conv A_{i_j}(p).
$$
The sign is independent of all choices. Indeed, the product of the
convex hulls is connected and the determinant is continuous and
never zero by \eqref{eq:reg}. Put $\sigma_\varnothing(p)=1$.

\subsection{An affine function for each index set}
For $1\le r=|I|\le m$ apply Lemma~\ref{lem:extrema} with all signs
equal to $1$ to the $r$ sets $v_{r+1}(\conv A_i)$, $i\in I$. Its
independence assumption is exactly \eqref{eq:reg} in dimension $r$.
This gives a unique $a\in\R^r$ for which the affine function
$$
 \Delta_{p,I}(q)=x_{r+1}(q)-x_{r+1}(p)-a\cdot v_r(q)
 \quad\text{satisfies}\quad
 \max_{q\in A_i(p)}\Delta_{p,I}(q)=0\quad(i\in I).
 \numbered{eq:delta}
$$
An affine function has the same maximum on a finite set and its
convex hull, so in each $A_i$ there is an actual point of equality.
For $I=\varnothing$ put $\Delta_{p,\varnothing}(q)=x_1(q)-x_1(p)$.
In all cases $\Delta_{p,I}(p)=0$ and its zero set is a hyperplane.

For $s\notin I$, the function $\Delta_{p,I}$ has no zero in $\conv A_s$.
Such a zero together with one from each $A_i$, $i\in I$, would give
$r+1$ vectors in the linear hyperplane $z=a\cdot u$ of $\R^{r+1}$,
contrary to \eqref{eq:reg}. For $r=0$ this follows from the ordering.
Thus the following two cases are exhaustive and disjoint for every $s$,
$$
 C_s^I(p)=
 \begin{cases}
 B_s(p),&\Delta_{p,I}(q)\le0\quad\text{for every }q\in A_s(p),\\
 -B_s(p),&\Delta_{p,I}(q)>0\quad\text{for every }q\in A_s(p).
 \end{cases}
 \numbered{eq:sign}
$$
The product $B_sC_s^I$ specifies which of the two inequalities holds.

\begin{lemma}\named{lem:orientation}{The determinant sign after inserting one index}
For $|I|\le m$ and $s\notin I$,
$$
 \sigma_{I\cup\{s\}}(p)
 =(-1)^{1+|\{i\in I:i>s\}|}\sigma_I(p)\, B_s(p) C_s^I(p).
 \numbered{eq:signid}
$$
\end{lemma}
\begin{proof}
Use a point of equality from each $A_i$, $i\in I$, in increasing order
of $i$, and append any $q\in A_s$ as the final column in dimension
$r+1$. Subtract from the last row the linear combination of the first
$r$ rows with coefficients $a_1,\ldots,a_r$. Only its last entry
$\Delta_{p,I}(q)$ can be nonzero, and its sign is $-B_s C_s^I$.
Expansion along that row gives the factor $\sigma_I$. Moving the
appended column to its correct position requires $|\{i\in I:i>s\}|$
transpositions. The same identity for $I=\varnothing$ reads
$\sgn(x_1(q)-x_1(p))=-B_s$.
\end{proof}

\newpage
\subsection{Two maxima over subsets of points}\label{sec:max}
Consider a family $\A$ of pairs $(p,I)$ with $p\in G$, $I\subseteq[k]$
and $|I|\le m$. Define
$$
 U(\A)=\max\bigl\{|S|:S\subseteq Q,\ 
 \forall p\in S\ \exists I\
 [(p,I)\in\A\ \land\ \forall q\in S,\ \Delta_{p,I}(q)\le0]\bigr\}.
 \numbered{eq:U}
$$
Define $D(\A)$ by using $\Delta_{p,I}(q)\ge0$ in place of
$\Delta_{p,I}(q)\le0$. At each $p$ the hyperplane $\Delta_{p,I}=0$
can depend on $p$ but the same choice must work for all $q\in S$.
Both maxima count distinct points, and the empty set is allowed.

\begin{lemma}\named{lem:convex}{Convex position from affine inequalities}
Both $U,D$ are nondecreasing under inclusion. They vanish on the
empty family, and $1\le U(\A),D(\A)\le M$ for nonempty $\A$.
\end{lemma}
\begin{proof}
Enlarging $\A$ preserves every available choice of $I$. A pair
$(p,I)$ suffices for the singleton $\{p\}$. Suppose $S$ satisfies
either definition and $p=\sum_{q\in S\setminus\{p\}}\lambda_q q$
is a convex combination. For the chosen $I$ at $p$,
$$
 0=\Delta_{p,I}(p)=
 \sum_{q\in S\setminus\{p\}}\lambda_q\Delta_{p,I}(q).
$$
The summands are all nonpositive for $U$ and all nonnegative for $D$.
Hence every point with positive coefficient, as well as $p$, belongs
to $\{\Delta_{p,I}=0\}$. These points are affinely dependent, but
there are at most $d$ of them by general position and every such
subset is affinely independent. Thus $S$ is in convex position.
\end{proof}

Suppose all pairs in $\A$ have the same $B_1,\ldots,B_{s-1}$.
They therefore have a common $Q_{s-1}(p)$, with the same two halves
$L<R$. With $b\in\pmset$, put
$$
 \A_b^+=\{(p,I)\in\A:B_s=b,\ C_s^I=b\},\qquad
 \A_b^-=\{(p,I)\in\A:B_s=b,\ C_s^I=-b\}.
$$
The subscript gives the half containing $p$. The superscript is the
sign of $B_sC_s^I$. We write $-$ and $+$ for $-1$ and $1$ in subscripts.

\begin{lemma}\named{lem:join}{Combining two sets across a bisection}
At each such bisection,
$$
 U(\A_-^+)+U(\A_+^+)\le U(\A),\qquad
 D(\A_-^-)+D(\A_+^-)\le D(\A).
 \numbered{eq:join}
$$
\end{lemma}
\begin{proof}
Take sets $S_-\subseteq L$ and $S_+\subseteq R$ attaining the two
$U$ maxima. For $p\in S_-$ its choice of $I$ satisfies
$\Delta_{p,I}(q)\le0$ for $q\in S_-$ by \eqref{eq:U} and for
$q\in S_+$ by \eqref{eq:sign} since $S_+\subseteq R=A_s(p)$.
For $p\in S_+$, its choice of $I$ gives $\Delta_{p,I}(q)\le0$ on
$S_+$ by \eqref{eq:U} and on $S_-$ by $S_-\subseteq L=A_s(p)$ and
\eqref{eq:sign}. Thus $S_-\cup S_+$ satisfies \eqref{eq:U} for
$\A$, and the union is disjoint.

For the two $D$ maxima each chosen function is nonnegative on its
own set by definition and strictly positive on the other by
\eqref{eq:sign}. The union again satisfies the required inequalities.
\end{proof}

\newpage
\section{Conditional entropy of the halves}\label{sec:entropy}
All random variables in this proof have finite ranges. For a random
variable $Y$ with probabilities $p_y$, let $\HH(Y)=-\sum_y p_y\log p_y$
with $0\log0=0$. Conditional entropy $\HH(Y\mid W)$ is the average
of the entropies of the conditional laws given $W=w$, over $w$ of
positive probability. For $Y\in\pmset$ this gives
$\HH(Y\mid W)=\E h(\Pr(Y=1\mid W))$, where
$h(x)=-x\log x-(1-x)\log(1-x)$.
We use the chain rule
$\HH(Y,Z\mid W)=\HH(Y\mid W)+\HH(Z\mid W,Y)$, obtained by factoring
conditional probabilities. Concavity of $-x\log x$ implies that
adding conditioning variables cannot increase conditional entropy.
If $Y$ has at most $a$ possible values, concavity of $\log$ gives
$\HH(Y)=\sum_{p_y>0}p_y\log(1/p_y)\le\log a$.

\begin{lemma}[Two signs]\named{lem:binary}{Entropy of two signs and their product}
For any random signs $B,C\in\pmset$,
$$
 \HH(B)+\HH(C)\le1+16\HH(B\mid BC).
 \numbered{eq:binary}
$$
\end{lemma}
\begin{proof}
Put $p_\eta=\Pr(BC=\eta)$,
$r_\eta=\min_{b=\pm1}\Pr(B=b,BC=\eta)$ and $e=r_{-1}+r_1$.
Expanding the sum of the two minima gives
$$
 e=\min\{\Pr(B=-1),\Pr(B=1),\Pr(C=-1),\Pr(C=1)\}.
$$
Indeed, choosing one of the two joint outcomes for each product
sign fixes either $B$ or $C$. Thus the smaller of $\HH(B),\HH(C)$ is
$h(e)$. Since $h(x)\ge2x$ for $0\le x\le1/2$ by concavity,
$$
 \HH(B\mid BC)=\sum_{\eta:p_\eta>0}p_\eta h(r_\eta/p_\eta)\ge2e.
$$
If $e\ge1/16$, the claim follows from $\HH(B)+\HH(C)\le2$.

Suppose $e<1/16$. If $\min_\eta p_\eta<1/16$, one sign is constant
except on an event of probability $e$, and the product is constant
except on an event of probability less than $1/16$. Outside their union
the other sign is constant. Hence
$\HH(B)+\HH(C)\le h(1/16)+h(1/8)<1$, using
$h(x)<x\log(4/x)$ for $0<x<1$. This estimate follows from
$-(1-x)\ln(1-x)\le x$ and $1/\ln2<2$.

Otherwise $p_\eta\ge1/16$ for both signs. Since
$r_\eta\le r_\eta/p_\eta\le1/2$ and $h$ is increasing on $[0,1/2]$,
$$
 \HH(B\mid BC)\ge\tfrac1{16}\bigl(h(r_{-1})+h(r_1)\bigr)
 \ge\tfrac1{16}h(e).
$$
The last inequality follows from concavity and $h(0)=0$ by
$h(r_\eta)\ge(r_\eta/e)h(e)$ if $e>0$. Since the larger entropy
is at most one, this proves \eqref{eq:binary}.
\end{proof}

\begin{proposition}\named{prop:entropy}{Several families of signs at once}
Let $p$ be a random point in $G$ with any distribution. Let $V$ be a
finite random variable and let $I_1,\ldots,I_t$ be functions of $V$
with $I_j\subseteq[k]$ and $|I_j|\le m$. Write $B=B(p)$,
$B_{<s}=(B_1,\ldots,B_{s-1})$ and $C_{\le s}^I=(C_1^I,\ldots,C_s^I)$.
Then
$$
 \begin{aligned}
 &\sum_{s=1}^k\bigl(1-\HH(B_s\mid V,B_{<s},C_{\le s}^{I_1},
                         \ldots,C_{\le s}^{I_t})\bigr)\\
 &\hspace{12mm}\le(1+2t)\bigl(k-\HH(B\mid V)\bigr)+128t\log M .
 \end{aligned}
 \numbered{eq:entropy}
$$
\end{proposition}

\newpage
\subsection{Observing a subset of the signs}
\begin{proof}[Proof of Proposition~\ref{prop:entropy}]
First take one $I$ determined by $V$ and write $C_s=C_s^I(p)$.
Fix $R\subseteq[k]$. For $1\le s\le k+1$ let
$$
 V_s=(V,B_{<s},(C_j)_{j\in R,\,j<s}).
$$
For the realized value of $V_s$ let $\A_s$ be the family of all pairs
$(p,I)$ having positive conditional probability given this value.
It contains the sampled pair and all its elements have the same
$B_{<s}$. For $s\le k$ put $e_s(R)=\HH(B_s\mid B_s C_s,V_s)$.

\smallskip
\noindent\emph{A bound for fixed $R$.}
Suppose $s\in R$ and fix a value of $V_s$.
If $B_sC_s=1$ and $B_s=b$, then $\A_{s+1}=(\A_s)_b^+$.
Conditional on $V_s$ and $B_s C_s=1$, let $p_b$ be the probability
of $B_s=b$, ignoring the case where the conditioning event has probability
zero. By \eqref{eq:join}, the ratios
$u_b=U((\A_s)_b^+)/U(\A_s)$ satisfy $\sum_b u_b\le1$ and $u_b>0$
whenever $p_b>0$. Concavity of $\log$ gives
$$
 \sum_{b:p_b>0}p_b\log\frac{u_b}{p_b}
 \le\log\sum_{b:p_b>0}u_b\le0.
$$
Thus the conditional mean of $\log(U(\A_s)/U(\A_{s+1}))$ is at
least $-\sum_b p_b\log p_b$. When $B_s C_s=-1$ use the ratios
$D((\A_s)_b^-)/D(\A_s)$ and the second inequality of \eqref{eq:join}.
Both maxima are nonincreasing at every step by inclusion.
Averaging over $B_sC_s$ and $V_s$ therefore yields
$$
 \E\log\frac{U(\A_s)D(\A_s)}{U(\A_{s+1})D(\A_{s+1})}
 \ge e_s(R)\qquad(s\in R).
$$
Summing over all steps cancels consecutive logarithms. Each initial
maximum is at most $M$ and each final maximum at least one. Hence
$\sum_{s\in R}e_s(R)\le2\log M$.

\smallskip
\noindent\emph{Averaging over $R$.}
By Lemma~\ref{lem:binary} applied conditionally on $V_s$,
$\sum_s\HH(C_s\mid V_s)\le k-\sum_s\HH(B_s\mid V_s)+16\sum_s e_s(R)$.
Since $V,B$ determine $I,p$ and all signs, the chain rule gives
$$
 \HH(B\mid V)=\sum_s\HH(B_s\mid V_s)+
                \sum_{s\in R}\HH(C_s\mid V_s,B_s).
$$
Substitute for the first sum and use
$\HH(C_s\mid V_s,B_s)\le\HH(C_s\mid V_s)$ to cancel the terms for
$s\in R$. Conditioning also on all earlier $C_j$ gives
$$
 \sum_{s\notin R}\HH(C_s\mid V,B_{<s},C_{<s})
 \le k-\HH(B\mid V)+16\sum_s e_s(R).
 \numbered{eq:masked}
$$
Choose $R$ independently of $(p,V)$, including each index independently
with probability $1/2$. Since $e_s(R)$ uses only $R\cap[s-1]$,
$\E_R\sum_s e_s(R)=2\E_R\sum_{s\in R}e_s(R)\le4\log M$.
Each summand on the left of \eqref{eq:masked} is included with probability
$1/2$. Thus
$$
 \sum_s\HH(C_s\mid V,B_{<s},C_{<s})
 \le 2\bigl(k-\HH(B\mid V)\bigr)+128\log M.
 \numbered{eq:single}
$$
\noindent\emph{Several index sets.}
Expand the conditional entropy given $V$ in order of increasing $s$,
placing $C_s^{I_1},\ldots,C_s^{I_t}$ immediately before $B_s$.
The total is $\HH(B\mid V)$. For each $I_j$, the sum of its terms is
at most \eqref{eq:single} because the extra conditioning can only
decrease entropy. Subtract the terms for $B_s$ from $k$ to obtain
\eqref{eq:entropy}.
\end{proof}

\newpage
\section{Counting projected simplices}\label{sec:simplex}
For $p\in G$ and $I=\{i_1<\cdots<i_m\}\subseteq[k]$, put $(p,I)\in\F$
if for every $q_j\in\conv A_{i_j}(p)$, $1\le j\le m$, we have
$$
 0\in\interior\conv\{v_{m-1}(q_1),\ldots,v_{m-1}(q_m)\}.
 \numbered{eq:inside}
$$
The interior is taken in $\R^{m-1}=\R^{d-2}$. Before translating
by $p$, this asks that the first $d-2$ coordinates of $p$ lie in the
interior of the simplex formed by those coordinates of the $q_j$.
In dimension three it suffices that the two blocks occur on opposite
sides of $x_1(p)$. The following example explains the additional
condition in dimension four.

\begin{center}
\begin{tikzpicture}[x=1.07cm,y=1.01cm,font=\small]
\begin{scope}
\fill[accent!10] (3,0)--(-2,2)--(-1,-1)--cycle;
\draw[folio,->](-2.6,0)--(3.69,0) node[right]{$x_1$};
\draw[folio,->](0,-1.27)--(0,2.45) node[above]{$x_2$};
\draw[accent,semithick] (3,0)--(-2,2)--(-1,-1)--cycle;
\foreach \x/\y in {3/0,-2/2,-1/-1}
 \fill[accent] (\x,\y) circle(2.3pt);
\node[above right=1pt] at (3,0) {$u_1$};
\node[left=1pt] at (-2,2) {$u_2$};
\node[left=1pt] at (-1,-1) {$u_3$};
\fill[ink] (0,0) circle(2pt) node[below left] {$0$};
\node[accent] at (.35,-1.67) {$4u_1+3u_2+6u_3=0$};
\end{scope}
\begin{scope}[shift={(7.5,0)}]
\fill[rust!9] (3,1)--(-2,.5)--(-1,2)--cycle;
\draw[folio,->](-2.6,0)--(3.69,0) node[right]{$x_1$};
\draw[folio,->](0,-1.27)--(0,2.45) node[above]{$x_2$};
\draw[rust,semithick] (3,1)--(-2,.5)--(-1,2)--cycle;
\foreach \x/\y in {3/1,-2/.5,-1/2}
 \fill[rust] (\x,\y) circle(2.3pt);
\node[right=1pt] at (3,1) {$u_1$};
\node[left=1pt] at (-2,.5) {$u_2$};
\node[above=1pt] at (-1,2) {$u_3$};
\fill[ink] (0,0) circle(2pt) node[below left] {$0$};
\node[rust] at (.35,-1.67) {$u_1+2u_2-u_3=0$};
\end{scope}
\end{tikzpicture}
\parbox{.97\linewidth}{\small\textbf{Figure 1.}
Two lists of vectors $u_j=v_2(q_j)$ with the same first coordinates.
On the left the vectors are $(3,0),(-2,2),(-1,-1)$.
On the right they are $(3,1),(-2,1/2),(-1,2)$, so every convex
combination has strictly positive second coordinate.}
\end{center}

\begin{proposition}\named{prop:many}{Number of projected simplices}
With $G$ and $M$ as in Section~\ref{sec:signs}, for some $K_d>0$,
$$
 \left|\frac{|\F|}{|G|}-2^{1-m}\binom{k}{m}\right|
 \le K_d\,k^{m-1/2}\sqrt{\log k}.
 \numbered{eq:many}
$$
Thus $|\F|\ge c\,2^k k^m$ for large $k$, where $c>0$ depends only on $d$.
\end{proposition}

\begin{proof}
For any choice of the $q_j$, form the $(m-1)\times m$ matrix with
columns $v_{m-1}(q_j)$. By \eqref{eq:reg} every maximal minor is
nonzero. Its kernel is one-dimensional. Expansion of a determinant
with a repeated row gives a kernel vector whose $j$th coordinate
is $(-1)^j$ times the minor obtained by deleting column $j$.
Its signs are
$$
 \gamma_{i_j}(p,I)=(-1)^j\sigma_{I\setminus\{i_j\}}(p),
 \qquad j=1,\ldots,m .
$$
A kernel vector with all entries positive can be divided by its
coordinate sum to give strictly positive barycentric coordinates
of zero. It also implies affine independence, since no nonzero kernel
vector then has coordinate sum zero. Conversely, \eqref{eq:inside}
forces the $m$ points to span $\R^{m-1}$ affinely, and the barycentric
coordinates of an interior point are all positive. Thus membership in
$\F$ is equivalent to equality of all $m$ signs, independently of the
chosen points.

\newpage
Choose $p$ uniformly from $G$ for the rest of this proof.
For each $I$ we have the indicator identity
$$
 \ind_{\{(p,I)\in\F\}}
 =2^{1-m}\!\sum_{\substack{E\subseteq I\\|E|\ {\rm even}}}
          \prod_{i\in E}\gamma_i(p,I).
 \numbered{eq:parity}
$$
Indeed the sum of $\prod_i(1+\gamma_i)$ and $\prod_i(1-\gamma_i)$
has twice the even terms and no odd terms. This sum equals $2^m$
if all signs agree and zero otherwise. The empty term of
\eqref{eq:parity} gives the main term in \eqref{eq:many} after summation.

\smallskip
\noindent\emph{Fixing all but one index.}
Fix $J\subseteq[k]$ of size $m-1$ and $K\subseteq J$ of odd size.
For each $s\notin J$ set $I=J\cup\{s\}$ and $E=K\cup\{s\}$. Define
the single sign
$$
 V=\sigma_J(p)\prod_{i\in K}\sigma_{J\setminus\{i\}}(p).
$$
This random variable is the same for every $s\notin J$.
The factor $\gamma_s$ gives $\sigma_J$ up to a fixed sign.
For $i\in K$, use \eqref{eq:signid} with index set $J\setminus\{i\}$
and new index $s$. The determinant in $\gamma_i$ contributes
$\sigma_{J\setminus\{i\}}B_s C_s^{J\setminus\{i\}}$ up to a sign
depending only on $J,i,s$. Since $|K|$ is odd, $B_s^{|K|}=B_s$.
Taking the absolute value \emph{after} expectation removes precisely
the deterministic signs and gives
$$
 \left|\E\prod_{i\in E}\gamma_i(p,I)\right|
 =\left|\E\left[B_s V\prod_{i\in K} C_s^{J\setminus\{i\}}\right]\right|.
 \numbered{eq:singlebit}
$$

\noindent\emph{Bounding the correlations.}
Let $W_s=(V,B_{<s},(C_{\le s}^{J\setminus\{i\}})_{i\in K})$.
Since $B$ determines $p$ and $V$ is one sign,
$\HH(B\mid V)=\log|G|-\HH(V)\ge k-2$.
Proposition~\ref{prop:entropy} with the $|K|$ fixed index sets
$J\setminus\{i\}$ and $M\le k^m$ gives
$\sum_s(1-\HH(B_s\mid W_s))=O_d(\log k)$.
For a sign $B_s$ its conditional mean is $2\Pr(B_s=1\mid W_s)-1$.
The inequality $1-h(x)\ge2(x-1/2)^2/\ln 2$ follows from
$h(1/2)=1$, $h'(1/2)=0$ and $-h''(x)=1/(x(1-x)\ln2)\ge4/\ln2$,
with continuity at the endpoints. Hence
$$
 \E\!\left[(\E[B_s\mid W_s])^2\right]
 \le 2\ln2\,\bigl(1-\HH(B_s\mid W_s)\bigr).
$$
All factors other than $B_s$ on the right of \eqref{eq:singlebit} are
signs determined by $W_s$. Conditioning on $W_s$ and using
Cauchy--Schwarz for the expectation and for the sum over $s$ gives
$$
 \sum_{s\notin J}
 \left|\E\prod_{i\in K\cup\{s\}}\gamma_i(p,J\cup\{s\})\right|
 \le \left(k\sum_s\E[(\E[B_s\mid W_s])^2]\right)^{1/2}
 = O_d(\sqrt{k\log k}).
$$
There are $\binom{k}{m-1}$ choices of $J$ and $2^{m-2}$ choices of
$K$. Every nonempty even $E\subseteq I$ occurs once for each
$s\in E$ by taking $J=I\setminus\{s\}$ and $K=E\setminus\{s\}$.
Since $\sum_{|I|=m}\Pr((p,I)\in\F)=|\F|/|G|$, the triangle
inequality in \eqref{eq:parity} now gives
$$
 \left|\frac{|\F|}{|G|}-2^{1-m}\binom{k}{m}\right|
 \le 2^{1-m}\binom{k}{m-1}2^{m-2}\,C'_d\sqrt{k\log k}.
$$
Here $C'_d$ is a constant in the preceding correlation bound.
The ratio of this error bound to the main term is
$O_d(\sqrt{\log k/k})$. For large $k$ this ratio is less than $1/2$,
so $|\F|\ge2^{-m}|G|\binom{k}{m}\ge c\,2^k k^m$.
\end{proof}

\newpage
\section{At most two hyperplanes}\label{sec:two}
For a pair $(p,I)\in\F$, the equation $\Delta_{p,I}(q)=0$ in
\eqref{eq:delta} now has $r=m=d-1$. Its coefficient vector
$a=(a_1,\ldots,a_m)$ describes the affine graph
$$
 x_d(q)=x_d(p)+\sum_{j=1}^m a_j\bigl(x_j(q)-x_j(p)\bigr).
$$
The indices $s$ for which $\max_{q\in A_s(p)}\Delta_{p,I}(q)=0$
are exactly the elements of $I$ by Section~\ref{sec:signs}.
In particular, for a fixed $p$ the vector $a$ determines $I$.

A prescription of $B_1,\ldots,B_k$ determines $p$ but can leave
$\binom{k}{m}$ possible index sets. We add a second choice at each
bisection. For $\A\subseteq\F$ with common $B_{<s}$ define
$$
 \begin{aligned}
 \A_b^0&=\{(p,I)\in\A:B_s(p)=b,\ s\notin I\},\\
 \A_b^1&=\{(p,I)\in\A:B_s(p)=b,\ C_s^I(p)=b\}
       =\A_b^+,\qquad b\in\pmset .
 \end{aligned}
 \numbered{eq:children}
$$
For a pair with $B_s=b$, choice $0$ requires that the graph have no
point of $A_s(p)$ on it. Choice $1$ requires $\Delta_{p,I}(q)\le0$
for every $q\in A_s(p)$. Both choices are possible if all these
inequalities are strict. If $s\in I$, only choice $1$ is possible.

Let $\Y=\pmset\times\{0,1\}$. For $y_s=(b,j)\in\Y$ use
$y_{<s}=(y_1,\ldots,y_{s-1})$ and $y_{\le s}=(y_1,\ldots,y_s)$.
Recursively define
$$
 \A(\varnothing)=\F,\qquad
 \A(y_{\le s})=(\A(y_{<s}))_b^j
 \quad\text{using \eqref{eq:children} at step }s .
 \numbered{eq:paths}
$$

\begin{lemma}\named{lem:two}{At most two pairs for each full sequence}
For every $y\in\Y^k$ we have $|\A(y)|\le2$.
\end{lemma}
\begin{proof}
If the family is nonempty, the first components of the $y_s$ specify
one point $p$ for all its pairs. Fix $(p,I)\in\A(y)$ with coefficient
vector $a$. Choose $q_i\in A_i(p)$ with $\Delta_{p,I}(q_i)=0$ for each
$i\in I$. At all these indices the second component of $y_i$ must be
$1$. Thus for any $(p,I')\in\A(y)$ with coefficient vector $a'$,
$\Delta_{p,I'}(q_i)\le0$. Subtraction gives
$$
 (a'-a)\cdot v_m(q_i)\ge0\qquad(i\in I).
 \numbered{eq:comp}
$$
By \eqref{eq:inside}, choose $\lambda_i>0$ with $\sum_{i\in I}\lambda_i=1$
and $\sum_{i\in I}\lambda_i v_{m-1}(q_i)=0$. Thus
$$
 \sum_{i\in I}\lambda_i v_m(q_i)=(0,\ldots,0,\tau),\qquad
 \tau=\sum_{i\in I}\lambda_i\bigl(x_m(q_i)-x_m(p)\bigr).
$$
If $\tau=0$, the $m$ vectors in this sum are linearly dependent,
contradicting \eqref{eq:reg}. Multiply \eqref{eq:comp} by $\lambda_i$
and sum over $i$. The first $m-1$ coefficients cancel, giving
$$
 (a'_m-a_m)\tau
 =\sum_{i\in I}\lambda_i(a'-a)\cdot v_m(q_i)\ge0.
$$

Since $\tau$ depends only on the fixed pair and its chosen points,
$a_m$ is the smallest $m$th coefficient among pairs in $\A(y)$ if
$\tau>0$, and the largest if $\tau<0$. If $a'_m=a_m$, all inequalities in
\eqref{eq:comp} are equalities by positivity of the $\lambda_i$.
The $m$ independent vectors $v_m(q_i)$ then force $a'=a$, so $I'=I$.
Each extreme accounts for at most one pair.
\end{proof}

\newpage
\section{The weighted count}\label{sec:weights}
Put $\delta=1/\log k$ and $\rho=\delta^2/16$. At a fixed sequence
$y_{<s}$ let $\A=\A(y_{<s})$.
Choose $b_*\in\pmset$ to minimize $U(\A_b^1)$ over $b$, taking
$b_*=-1$ in a tie. For $y_s\in\Y$ assign a positive weight
$\lambda(y_s\mid y_{<s})$ by the table
$$
 \begin{array}{c@{\qquad}cccc}
 \toprule
 y_s &(b_*,0)&(-b_*,0)&(b_*,1)&(-b_*,1)\\
 \midrule
 \lambda(y_s\mid y_{<s}) &1&1-\rho&(1+\delta)\rho&\rho\\
 \bottomrule
 \end{array}
$$
The weights for choice $0$ sum to $2-\rho$. For choice $1$, the
first inequality of \eqref{eq:join} bounds the sum of the two maxima.
The power $1+\delta$ allows an extra factor $1+\delta$ on the smaller
maximum, as shown next.

\begin{lemma}\named{lem:local}{The inequality for one bisection}
For each $s$ and each $y_{<s}$,
$$
 \sum_{y_s\in\Y}\lambda(y_s\mid y_{<s})\, U(\A(y_{\le s}))^{1+\delta}
 \le 2 U(\A(y_{<s}))^{1+\delta}.
 \numbered{eq:weighted}
$$
\end{lemma}
\begin{proof}
The two terms for choice $0$ sum to at most $(2-\rho)U(\A)^{1+\delta}$
by inclusion. Put $x=U(\A_{b_*}^1)$ and $z=U(\A_{-b_*}^1)$.
Then $x\le z$ and $x+z\le U(\A)$ by \eqref{eq:join}.
Convexity gives
$$
 (x+z)^{1+\delta}-z^{1+\delta}
 \ge (1+\delta)z^\delta x\ge(1+\delta)x^{1+\delta}.
$$
Thus the remaining two terms sum to at most
$\rho(x+z)^{1+\delta}\le\rho U(\A)^{1+\delta}$.
\end{proof}

Now choose $X=(p,I)$ uniformly from $\F$. This changes the law used
in the proof of Proposition~\ref{prop:many}. Given $X$ and the
previous choices $Y_{<s}$, let $Z_s=Z_s(X,Y_{<s})$ be the sum of
weights of choices whose new family contains $X$. Choose $Y_s$ by
$$
 \begin{aligned}
 Z_s&=\sum_{\substack{y_s\in\Y\\ X\in\A(Y_{<s},y_s)}}
                    \lambda(y_s\mid Y_{<s}),\\
 \Pr(Y_s=y_s\mid X,Y_{<s})&=
 \begin{cases}
 \lambda(y_s\mid Y_{<s})/Z_s,&X\in\A(Y_{<s},y_s),\\
 0,&\text{otherwise}.
 \end{cases}
 \end{aligned}
 \numbered{eq:law}
$$
Here $(Y_{<s},y_s)$ denotes concatenation. If $X\in\A(Y_{<s})$,
at least one choice is possible by \eqref{eq:children}. Hence $Z_s>0$
and induction gives $X\in\A(Y_1,\ldots,Y_k)$ with probability one.

\begin{lemma}\named{lem:total}{An estimate for all pairs}
Under this law,
$$
 \log|\F|\le k+1+(1+\delta)\log M-\sum_{s=1}^k\E\log Z_s .
 \numbered{eq:total}
$$
\end{lemma}
\begin{proof}
For $y\in\Y^k$ put $\Lambda(y)=\prod_{s=1}^k\lambda(y_s\mid y_{<s})$.
By Lemma~\ref{lem:two} and $U(\A(y))\ge1$ for a nonempty family,
$$
 \sum_{y\in\Y^k}\Lambda(y)|\A(y)|
 \le2\sum_{y\in\Y^k}\Lambda(y) U(\A(y))^{1+\delta}
 \le2^{k+1}M^{1+\delta}.
 \numbered{eq:all}
$$
The second inequality applies \eqref{eq:weighted} to the sums over
$y_k,y_{k-1},\ldots,y_1$ in that order and uses $U(\F)\le M$.

\newpage
For a fixed $X$ and a sequence $y$ with $X\in\A(y)$, multiplying
\eqref{eq:law} gives
$\Pr(Y=y\mid X)\prod_s Z_s(X,y_{<s})=\Lambda(y)$,
where $Y=(Y_1,\ldots,Y_k)$. All other sequences have probability zero
given $X$. Since $X$ is uniform, summing over the possible sequences
and then over $X$ yields
$$
 |\F|\,\E\!\left[\prod_s Z_s\right]
 =\sum_{X\in\F}\sum_{y:\,X\in\A(y)}\Lambda(y)
 =\sum_{y\in\Y^k}\Lambda(y)|\A(y)|.
$$
Use \eqref{eq:all}, take logarithms, and apply
$\log\E[\prod_s Z_s]\ge\sum_s\E\log Z_s$ by concavity.
\end{proof}

\subsection{The normalization factors}
Write $C_s=C_s^I(p)$. If $s\in I$, only $(B_s,1)$ gives a family
containing $X$, so $Z_s\ge\rho$. For $s\notin I$, the first choice
$(B_s,0)$ is always possible, and $(B_s,1)$ is possible exactly when
$B_s=C_s$. Adding their weights gives
$$
 \begin{array}{cccc}
 \toprule
 C_s&B_s&\text{Possible second components}&Z_s\\
 \midrule
 -b_*&-b_* &0,1 &(1-\rho)+\rho=1\\
 -b_*& b_* &0   &1\\
  b_*&-b_* &0   &1-\rho\\
  b_*& b_* &0,1 &1+(1+\delta)\rho\\
 \bottomrule
 \end{array}
$$

\begin{lemma}\named{lem:normal}{A lower bound for the sum of logarithms}
We have $\sum_{s=1}^k\E\log Z_s\ge m\log\rho-O_d(1)$.
\end{lemma}
\begin{proof}
The sequence $B$ specifies $p$, so $(I,B)$ and $X$ determine one
another. By Proposition~\ref{prop:many},
$$
 \HH(B\mid I)=\log|\F|-\HH(I)
 \ge \log(c\,2^k k^m)-\log\binom{k}{m}
 \ge k-O_d(1).
$$
Apply Proposition~\ref{prop:entropy} with $t=1$, $V=I$, $I_1=I$.
Since $M\le k^m$, we get
$$
 \sum_{s=1}^k\bigl(1-\HH(B_s\mid I,B_{<s},C_{\le s})\bigr)
 =O_d(\log k).
 \numbered{eq:cost}
$$

Fix $s$ and condition on $I,B_{<s},C_{\le s},Y_{<s}$. The preceding
choices determine $b_*$. Put
$q=\Pr(B_s=b_*\mid I,B_{<s},C_{\le s},Y_{<s})$.
We claim that
$$
 \Pr(B_s=1\mid I,B_{<s},C_{\le s},Y_{<s})
 =\Pr(B_s=1\mid I,B_{<s},C_{\le s}).
 \numbered{eq:indep}
$$
Indeed, for each prescribed sequence $y_{<s}$, membership of $X$ in
all the successive families through step $s-1$ depends only on
$I,B_{<s},C_{<s}$ by \eqref{eq:children}. If membership fails, the
probability of this sequence is zero. Otherwise each numerator in
\eqref{eq:law} depends only on the prescribed choices, and each
denominator uses only these choices and the indicated data. Thus
$\Pr(Y_{<s}=y_{<s}\mid X)$ is constant on every class of pairs
with fixed $I,B_{<s},C_{<s}$. It remains constant after fixing $C_s$
as well. For positive-probability histories this factor cancels in
the conditional probability, proving \eqref{eq:indep}.

\newpage
Since $q$ equals the right side of \eqref{eq:indep} or its complement,
symmetry of $h$ gives
$$
 \E h(q)=\HH(B_s\mid I,B_{<s},C_{\le s}).
 \numbered{eq:costbit}
$$
Suppose $s\notin I$. If $C_s=-b_*$, then $Z_s=1$ by the table.
If $C_s=b_*$, use natural logarithms to obtain
$$
 \begin{aligned}
 \E[\ln Z_s\mid I,B_{<s},C_{\le s},Y_{<s}]
   &=(1-q)\ln(1-\rho)+q\ln(1+(1+\delta)\rho)\\
   &\ge\rho\bigl(\delta/2+(2+\delta)(q-1/2)-2\rho\bigr)\\
   &\ge\rho\bigl(\delta/4-3|q-1/2|\bigr)\\
   &\ge-\frac{9\rho}{\delta}\bigl(1-h(q)\bigr).
 \end{aligned}
$$
For the first bound, use $\ln(1-x)\ge-x-x^2$ for $0\le x\le1/2$
and $\ln(1+x)\ge x-x^2/2$ for $x\ge0$. The coefficient of the
quadratic error is at most $(1-q)+q(1+\delta)^2/2\le2$. The second
bound uses $\rho\le\delta/16$ and $0<\delta\le1$. For the last bound,
expand $(3|q-1/2|-\delta/2)^2\ge0$ and use
$1-h(q)\ge(q-1/2)^2$ as proved in Section~\ref{sec:simplex}.
This lower bound is nonpositive, so it holds also if $C_s=-b_*$.

For each realization $|I|=m$ and
$\sum_{s\in I}\log Z_s\ge m\log\rho$. Divide the other estimates
by $\ln 2$, take expectations and extend the sum of nonnegative
errors from $s\notin I$ to all $s$. By \eqref{eq:costbit},
$$
 \sum_s\E\log Z_s\ge m\log\rho
 -\frac{9\rho}{\delta\ln2}
 \sum_s\bigl(1-\HH(B_s\mid I,B_{<s},C_{\le s})\bigr).
$$
The error is $O_d(1)$ by \eqref{eq:cost} and
$\rho/\delta=1/(16\log k)$.
\end{proof}

\subsection{Completion of the count}
\begin{proof}[Proof of Proposition~\ref{prop:count}]
Combining \eqref{eq:total} and Lemma~\ref{lem:normal} gives
$$
 \log\frac{|\F|}{2^k}
 \le 1+(1+\delta)\log M-m\log\rho+O_d(1).
$$
In the case $M\le k^m$ we have $M^\delta\le2^m$ and
$\rho^{-m}=16^m(\log k)^{2m}$. Exponentiating and applying the lower
bound from Proposition~\ref{prop:many} to the same family $\F$ yields
$$
 c\,2^k k^m\le|\F|\le C_d\,2^k M(\log k)^{2m}.
$$
Dividing by $C_d\,2^k(\log k)^{2m}$ gives
$M\ge(c/C_d)k^m/(\log k)^{2m}$. If $M>k^m$ the same conclusion holds
after decreasing the constant. This proves Proposition~\ref{prop:count}
and completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\noindent\textbf{The logarithmic factors.}
In Proposition~\ref{prop:selection}, $\ell$ refinements per bisection
give \eqref{eq:hit} with $\ell=\lceil D_d\log k\rceil$.
The size requirement $N\alpha_d^{k\ell}\ge n_d$ leads to the choice
$k=\lfloor\kappa_d\log N/\log\log N\rfloor$.
In the count, the $m$ indices in $I$ contribute the factor
$\rho^{-m}=16^m(\log k)^{2m}$. Taking the $m$th root and using
$\log k\le\log\log N$ accounts for the three powers of
$\log\log N$ in Theorem~\ref{thm:main}.
\end{document}